%% file: main.tex
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,booktabs}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=blue!55!black,urlcolor=blue!55!black]{hyperref}
\hypersetup{pdftitle={First differences of real-rooted integer polynomials and simplicial complexes},pdfauthor={Henry Shing and Xun Xie}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\title{First differences of real-rooted integer polynomials\\and simplicial complexes}
\author{Henry Shing and Xun Xie\\[0.4em]
\small Beijing Institute of Technology}
\date{November 23, 2026}

\begin{document}
\maketitle
\begin{abstract}
Let $H(t)=\sum_{i=0}^d h_it^i$ be a real-rooted polynomial with
nonnegative integer coefficients and $h_0=1$. We prove that every
strictly increasing initial segment of its coefficients has first
differences forming the face-number vector of a simplicial complex.
This answers Problem~2.10 in Brenti's list of open problems and
Question~4.4 of Kubitzke and Welker, without symmetry, monicity, or
degree restrictions. The proof combines a uniform additive estimate
for the Kruskal--Katona operator with a continuous inequality for
ultra-log-concave sequences. A classical trace bound for totally
positive algebraic integers supplies the necessary initial-coefficient
condition after the factors $1+t$ are removed. These factors are then
restored by a cone construction. In particular, the conclusion holds
for products of any number of real-rooted irreducible cubic factors
with nonnegative integer coefficients and constant term one.
\end{abstract}

\section{Introduction}
Real-rootedness imposes strong restrictions on coefficient sequences.
For nonnegative coefficients, Newton's inequalities give
ultra-log-concavity and hence unimodality. When the coefficients are
integers and the constant term is one, it is natural to ask whether
these numerical restrictions imply the existence of a combinatorial
object with prescribed face numbers.

We use the convention that the face-number vector of a finite
simplicial complex $\Delta$ includes the empty face:
\[
 (f_{-1}(\Delta),f_0(\Delta),\ldots,f_{k-1}(\Delta)),
 \qquad f_{-1}(\Delta)=1.
\]
Thus the entry with index $i$ in a vector $(g_0,\ldots,g_k)$ counts
faces of cardinality $i$. The complex $\{\varnothing\}$ has vector
$(1)$. The result of this paper is the following.

\begin{theorem}\label{thm:main}
Let $H(t)=\sum_{i=0}^d h_it^i\in\mathbb Z_{\ge0}[t]$ be of degree $d$,
have only real zeros, and satisfy $h_0=1$. If
\[
 h_0<h_1<\cdots<h_k,
\]
then there exists a finite simplicial complex with face-number vector
\[
 (h_0,h_1-h_0,h_2-h_1,\ldots,h_k-h_{k-1}).
\]
\end{theorem}

This is an affirmative answer to Brenti's Problem~2.10
\cite{Brenti2024} and to the earlier question of Kubitzke and Welker
\cite[Question~4.4]{KubitzkeWelker}. All the hypotheses are retained
from that question; in particular, $H$ need not be symmetric or monic.

\input{related_work}

\subsection{Notation and proof strategy}
For a real $x$ and an integer $j\ge0$, we use
\[
 \binom xj=\frac{x(x-1)\cdots(x-j+1)}{j!},\qquad\binom x0=1.
\]
For an integer $p\ge1$ and a positive integer $m$, its canonical
binomial expansion and its Kruskal--Katona raising are
\begin{equation}\label{eq:KK-definition}
 m=\sum_{i=s}^p\binom{a_i}{i},\qquad
 a_p>\cdots>a_s\ge s,\qquad
 K_p(m)=\sum_{i=s}^p\binom{a_i}{i+1}.
\end{equation}
Set $K_p(0)=0$. The Kruskal--Katona theorem
\cite{Kruskal1963,Katona1968} says that a positive integer vector
$(1,g_1,\ldots,g_k)$ is the face-number vector of a simplicial
complex if and only if
\begin{equation}\label{eq:KK-criterion}
 g_{p+1}\le K_p(g_p)\qquad(1\le p<k).
\end{equation}
These are the inequalities for ordinary simplicial complexes.
They differ from Macaulay's inequalities for multicomplexes.

Write $m=\binom xp$, with $x\ge p$, and set
$F_p(m)=\binom{x}{p+1}$. Two estimates bridge Newton's inequalities
and the discrete inequalities \eqref{eq:KK-criterion}. The first is
the purely combinatorial bound
\[
 K_p(m)\ge F_p(m)-\frac{m}{p+1}.
\]
The second asserts that, for a positive ultra-log-concave sequence of
order $d$ with $h_0=1$, $h_d\ge1$, and $h_1/d\ge3/2$, two successive
positive first differences $m=h_p-h_{p-1}$ and $h_{p+1}-h_p$, with
$p\ge3$, satisfy
\[
 h_{p+1}-h_p<F_p(m)-\frac{m}{p+1}.
\]
The latter estimate is valid even for real coefficients.

The trace theorem in Section~\ref{sec:arithmetic} gives $h_1/d\ge3/2$
after removing all factors $1+t$. Sections~\ref{sec:kk-rank-gap}
and~\ref{sec:continuous} prove the two estimates. The first two ranks
are handled directly in Section~\ref{sec:low-ranks}. A cone
construction in Section~\ref{sec:linear-closure} restores the factors
$1+t$, completing the proof in Section~\ref{sec:main-proof}.

\input{arithmetic}
\input{discrete}
\input{continuous}
\input{low_ranks}
\input{linear_closure}
\input{main_proof}

\input{references}
\end{document}

%% file: related_work.tex
\subsection{Related work}
Bell and Skandera \cite{BellSkandera} proved that the coefficient
sequence of a real-rooted polynomial with nonnegative integer
coefficients and constant term one
is an $M$-sequence, and asked whether it is the face-number vector
of a simplicial complex. Their question concerns the original
coefficients. Mu and Welker \cite{MuWelker} obtained sufficient
conditions for this coefficient-vector problem. The question of
Kubitzke and Welker addressed here instead concerns the initial
first differences.

A weaker first-difference conjecture, requiring Macaulay's
inequalities, was recorded by Welker
\cite[Conjecture~8, p.~70]{Welker2008}. Guo and Kang
\cite[Theorem~1.1]{GuoKang} resolved Brenti's symmetric polytope
question \cite[Problem~2.9]{Brenti2024}: every monic palindromic
real-rooted polynomial with nonnegative integer coefficients is the
$h$-polynomial of a simplicial convex polytope. Ferudun's recent
preprint \cite[Theorems~A and~B]{Ferudun} proves the $M$-sequence
conclusion for initial differences without symmetry, under the
weaker hypotheses $ih_i^2\ge(i+1)h_{i-1}h_{i+1}$. It explicitly
leaves the ordinary Kruskal--Katona strengthening open
\cite[Section~1.3 and Remark~6.3]{Ferudun}. Macaulay growth
allows repeated variables and is weaker than the squarefree growth
required for ordinary simplicial complexes.

A public repository \cite{Degree13} records a computer-assisted
proof of the precise initial-difference Kruskal--Katona assertion
for all degrees at most~13, with no coefficient-height bound. This
range already includes products of two cubic factors. Its proof uses a degree-sensitive
Newton bound and exact finite certificates; the unrestricted-degree
question is expressly outside its stated scope.

In a different setting, Zhang and Zhao \cite[Theorem~1.2]{ZhangZhao}
prove Kruskal--Katona inequalities for nonnegative integral
combinations of toric $g$-contribution polynomials with normalized
constant term. Their theorem applies to that specified family,
rather than arbitrary real-rooted polynomials.

Theorem~\ref{thm:main} establishes the ordinary simplicial conclusion
in every degree. Its proof uses the additive estimate for the
Kruskal--Katona operator and the trace-dependent continuous
inequality stated below, together with classical arithmetic input.

%% file: arithmetic.tex
\section{The arithmetic reduction}
\label{sec:arithmetic}

We use the following classical consequence of Siegel's trace theorem.
If $\alpha\ne1$ is a totally positive algebraic integer of degree
$e=[\mathbb Q(\alpha):\mathbb Q]$, then
\begin{equation}\label{eq:siegel-trace}
 \operatorname{Tr}_{\mathbb Q(\alpha)/\mathbb Q}(\alpha)
 \ge \frac32 e.
\end{equation}
Equality holds precisely for $\alpha=(3\pm\sqrt5)/2$.
Here totally positive means that every conjugate is strictly positive.
The result is Siegel's Theorem~III \cite{Siegel1945}; see also
\cite[Theorem~4.8(2), p.~43]{Serre2012} for this exact statement and
its equality case.  It also follows from Smyth's stronger trace estimate
with five explicit exceptional minimal polynomials
\cite[Theorem, p.~2]{Smyth1984}.

\begin{lemma}\label{lem:trace}
Let $H(t)\in\mathbb Z_{\ge0}[t]$ be real-rooted with $H(0)=1$.
Write
\[
 H(t)=(1+t)^rQ(t),\qquad r\ge0,\qquad Q(-1)\ne0,
\]
where all factors $1+t$ have been removed.  Then $Q\in\mathbb Z[t]$
and $Q(0)=1$.  If $e=\deg Q>0$ and
$Q(t)=\sum_{i=0}^e q_it^i$, then every $q_i$ is positive and
\[
 q_e\ge1,\qquad q_1\ge\frac32e.
\]
\end{lemma}

\begin{proof}
Take $d$ to be the actual degree of $H$.  Its nonnegative coefficients
and constant term $1$ imply that it has no nonnegative root.  Hence
\[
 H(t)=\prod_{i=1}^d(1+\lambda_i t),\qquad \lambda_i>0.
\]
Division by the monic polynomial $1+t$ preserves integer coefficients.
After all its occurrences have been removed, $Q$ is the product of
the remaining factors $1+\lambda_i t$.  Its coefficients are therefore
positive throughout its support, its constant term is $1$, and its
leading coefficient is a positive integer.

Suppose that $e>0$ and form
\[
 P(x)=x^eQ(-1/x)=\prod_{i=1}^e(x-\lambda_i).
\]
The polynomial $P$ is monic with integer coefficients, all its roots
are strictly positive, and $P(1)=Q(-1)\ne0$.  Factor it as
\[
 P=\prod_j f_j^{b_j},
\]
where the $f_j$ are distinct monic irreducible polynomials in
$\mathbb Z[x]$.  Every root $\alpha_j$ of $f_j$ is a totally positive
algebraic integer, and $f_j\ne x-1$.  Applying
\eqref{eq:siegel-trace} to each factor, with its multiplicity, gives
\[
 q_1=\sum_{i=1}^e\lambda_i
 =\sum_j b_j
   \operatorname{Tr}_{\mathbb Q(\alpha_j)/\mathbb Q}(\alpha_j)
 \ge\frac32\sum_j b_j\deg f_j
 =\frac32e.
\]
The monicity required here is that of $P$, which follows from
$Q(0)=1$; no monicity assumption on $Q$ is made.
\end{proof}

The weak inequality in Lemma~\ref{lem:trace} is necessary: the
polynomial $1+3t+t^2$ has coefficient of $t$ equal to $3/2$ times
its degree.

%% file: discrete.tex
\section{A discrete approximation for the Kruskal--Katona operator}
\label{sec:kk-rank-gap}

Recall the functions $K_p$ and $F_p$ from Section~1. The following estimate is independent of real-rootedness.

\begin{theorem}\label{thm:kk-rank-gap}
For all integers $p,m\ge1$,
\[
 F_p(m)-K_p(m)\le\frac{m}{p+1}.
\]
Equivalently,
\[
 m\le\binom{p+1+(p+1)K_p(m)/m}{p}.
\]
\end{theorem}
\begin{proof}
\medskip
\noindent\emph{Convexity and two induction reductions.}
For $S_p(x)=\sum_{j=0}^{p-1}(x-j)^{-1}$, differentiation gives
\[
 F_p'(m)=\frac{x-p+1/S_p(x)}{p+1}.
\]
Its derivative with respect to $x$ is positive, so $F_p$ is strictly
convex.  Write
\[
 m=M+r,\quad M=\binom ap,\quad
 0\le r<\binom a{p-1},\quad a\ge p.
\]
When $r=0$, the assertion is immediate. Assume henceforth that $r>0$.
The chord between $\binom ap$ and $\binom{a+1}p$ has slope
$(a-p+1)/p$.  Consequently, with
\[
 c=\frac{a-p+1}{p}-\frac1{p+1},
\]
one has
\begin{equation}\label{eq:rank-support-reduction}
 F_p(m)-\frac m{p+1}-K_p(m)
 \le-\frac M{p+1}+cr-K_{p-1}(r).
\end{equation}
Here $K_{p-1}(0)=0$.  For $r>0$, write $r=\binom y{p-1}$,
where $p-1\le y<a$.  A second consequence is
\begin{equation}\label{eq:rank-chord-recurrence}
 F_p(m)-K_p(m)
 \le\frac{r(a-y)}p+
       \bigl(F_{p-1}(r)-K_{p-1}(r)\bigr).
\end{equation}
We will use the following product bound:
\begin{equation}\label{eq:rank-product}
 \frac{\binom y{p-1}}{\binom a{p-1}}
 =\prod_{j=0}^{p-2}\frac{y-j}{a-j}
 \le\left(\frac ya\right)^{p-1}.
\end{equation}

\medskip
\noindent\emph{Base ranks $p\le3$.}
Rank one is exact.  At rank two, writing $m=\binom a2+r$ gives
\[
 F_2(m)-K_2(m)\le\frac{r(a-r)}2\le\frac m4\le\frac m3.
\]
The middle inequality is equivalent to
$(a-2r)(a-2r-1)\ge0$, since $a,r$ are integers.
At rank three, the rank-two quarter bound and
\eqref{eq:rank-chord-recurrence} give the desired quarter bound
when $a\ge5$: indeed
\[
 \frac{r(a-y)}{3M}
 \le\frac{a}{3(a-2)}\left(\frac23\right)^2
 \le\frac{20}{81}<\frac14.
\]
For $a=3$, $m\le3$ and $K_3(m)=0$, so $x<4$ suffices.
For $a=4$, the six possibilities are
\[
 (m,K_3(m))=(4,1),(5,1),(6,1),(7,2),(8,2),(9,3).
\]
For the first three, $4+4K_3(m)/m\ge14/3>9/2$ and
$\binom{9/2}3=105/16>6$; for the last three,
$4+4K_3(m)/m\ge5$ and $\binom53=10>9$.
This proves the theorem through rank three.

\medskip
\noindent\emph{Large top index: $a\ge2p$, $p\ge4$.}
Assume the theorem in lower ranks.  Applying it to $r>0$ in
\eqref{eq:rank-support-reduction} shows that it is enough to prove
\[
 \binom y{p-1}\bigl((p+1)(a-y)+1\bigr)\le pM.
\]
By \eqref{eq:rank-product}, the ratio of the left side to $pM$ is
at most
\[
 \frac{(p+1)(a-y)+1}{a-p+1}\left(\frac ya\right)^{p-1}.
\]
Maximizing the right side on the larger interval $0\le y\le a$
gives at most
\[
 \frac{(p+1)a}{p(a-p+1)}
 \left(\frac{p-1}{p}\right)^{p-1}
 \left(1+\frac1{(p+1)a}\right)^p.
\]
For $a\ge2p$ the first factor is at most $2$.  The middle factor
is at most $(3/4)^3=27/64$ for $p\ge4$: the function
$(z-1)\log(1-1/z)$ decreases for $z>1$, since its derivative is
$\log(1-1/z)+1/z<0$.  Finally,
\[
 (1+z)^p\le\frac1{1-pz}\quad(0\le pz<1)
\]
follows by bounding each binomial coefficient by $p^j$ and summing
a geometric series.  Here $pz\le1/[2(p+1)]\le1/10$, so the last
factor is at most $10/9$.  The displayed ratio is therefore at most
$2(27/64)(10/9)=15/16<1$.

\medskip
\noindent\emph{Bounding the canonical tail.}
It remains to consider $p\le a<2p$.
For a rank-$i$ digit define
\[
 f_i(A)=c\binom Ai-\binom A{i+1}\qquad(A\ge i-1).
\]
Since
\[
 f_i(A+1)-f_i(A)
 =\binom A{i-1}\left(c-\frac{A-i+1}{i}\right),
\]
the maximum is attained at $A_i=\lfloor i(1+c)\rfloor$.
Missing digits correspond to $A=i-1$ and give zero, so this
independent digit maximum bounds every canonical tail.
For $1\le i\le p-1$,
\[
 A_i=\left\lfloor\frac{ai}{p}+\frac{i}{p(p+1)}\right\rfloor
     =\left\lfloor\frac{ai}{p}\right\rfloor.
\]
The equality uses the fact that the fractional part of $ai/p$ is
an integer multiple of $1/p$, while $0<i/[p(p+1)]<1/p$.
Thus it suffices to prove
\begin{equation}\label{eq:rank-floor-target}
 S:=\sum_{i=1}^{p-1}
 \left[c\binom{\lfloor ai/p\rfloor}{i}
       -\binom{\lfloor ai/p\rfloor}{i+1}\right]
 \le\frac M{p+1}.
\end{equation}
If $a=p$, the original $m$ lies between $1$ and $p$, and
$K_p(m)=0$, $x<p+1$ prove the theorem directly.
Put $k=a-p$, so $1\le k\le p-1$ and
\[
 c=\frac kp+\frac1{p(p+1)}.
\]
For $k=1$, all $A_i=i$, whence
\[
 S=(p-1)c=1-\frac2{p(p+1)}<1=\frac M{p+1}.
\]

\medskip
\noindent\emph{Complementary-rank identity.}
Assume $k\ge2$, and put
\[
 N_j=\left\lceil\frac{aj}{k}\right\rceil-1,
 \quad
 L=\sum_{j=1}^{k-1}\binom{N_j}{j},
 \quad R=\sum_{j=1}^{k-1}\binom{N_j}{j+1}.
\]
The $N_j$ strictly increase, so this is a canonical expansion and
$R=K_{k-1}(L)$.  Grouping the indices $0\le i\le p-1$ according
to $j=\lfloor ki/p\rfloor$, and applying the hockey-stick identity
to each group, gives
\begin{align*}
 \sum_{i=0}^{p-1}\binom{i+\lfloor ki/p\rfloor}{i}
   &=\binom{a-1}{k}-R,\\
 \sum_{i=0}^{p-1}\binom{i+\lfloor ki/p\rfloor}{i+1}
   &=\binom{a-1}{k-1}-1-L.
\end{align*}
For completeness, group $j$ runs from $\lceil pj/k\rceil$ to
$\lceil p(j+1)/k\rceil-1$; the two sums over it equal the
differences of $\binom{i+j+1}{j+1}$ and $\binom{i+j+1}{j}$,
respectively.  Pascal's identity telescopes the group boundaries
to the two displayed formulas.
As $pc-k=1/(p+1)$, these formulas yield
\begin{equation}\label{eq:rank-duality}
 S=\frac{M}{a(p+1)}+1-c+L-cK_{k-1}(L).
\end{equation}
Therefore \eqref{eq:rank-floor-target} is equivalent to
\begin{equation}\label{eq:rank-dual-target}
 L-cK_{k-1}(L)
 \le\frac{a-1}{a}\frac M{p+1}+c-1.
\end{equation}

\medskip
\noindent\emph{Bounding the smaller-rank expression.}
Here $k-1<p$.  Write $L=\binom y{k-1}$.
Since $N_{k-1}+1=\lceil a(k-1)/k\rceil\le a-2$,
the canonical expansion implies $L<\binom a{k-1}$ and hence $y<a$.
The induction hypothesis gives
\[
 K_{k-1}(L)\ge\frac Lk(y-k).
\]
Since $c>k/p$ and $a=p+k$, one has $k+k/c<a$.
Consequently,
\begin{align*}
 L-cK_{k-1}(L)
 &\le\frac ck\left(k+\frac kc-y\right)\binom y{k-1}\\
 &<\frac ck(a-y)\binom y{k-1}\\
 &\le\frac M{p+1}\,\frac{ca}{k}
             \left(\frac{k-1}{k}\right)^{k-1}.
\end{align*}
The last step uses the product bound with denominator
$\binom a{k-1}=kM/(p+1)$, followed by maximizing
$(a-y)(y/a)^{k-1}$ on $0\le y\le a$.
We now verify that this upper bound is at most the right side of
\eqref{eq:rank-dual-target}, apart from the small pairs in the final table.

\medskip
\noindent\emph{The cases $k=2$ and $k=3$.}
For $k=2$, the right side of \eqref{eq:rank-dual-target} minus
the last upper bound is exactly
\[
 \frac{2p^3-11p^2-8p+12}{8p(p+1)}.
\]
At $p=6+z$ its numerator is
$2z^3+25z^2+76z\ge0$; the pairs $p=3,4,5$ are in the table.
For $k=3$, the analogous difference is
\[
 \frac{15p^4+23p^3-326p^2-120p+360}{162p(p+1)}.
\]
At $p=5+z$ its numerator is
$15z^4+323z^3+2269z^2+5845z+3860>0$.
Only $p=4$ remains for the table.

\medskip
\noindent\emph{All $k\ge4$.}
For $p\ge k+1$ and $k\ge2$,
\[
 \frac{ca}{k}<2.
\]
Indeed this is equivalent to
$k(p+1)(p-k)>p+k$; the left minus right is increasing in $p$,
and at $p=k+1$ equals $k^2-1>0$.
Also $((k-1)/k)^{k-1}\le27/64$ for $k\ge4$, and
$(a-1)/a\ge8/9$ since $a\ge9$.
The right side of \eqref{eq:rank-dual-target} minus the upper
bound is thus greater than or equal to
\[
 \frac{13}{288}\frac M{p+1}-1.
\]
Except when $(p,k)=(5,4)$, one has $M/(p+1)\ge30$, so this is
positive.  To see the stated lower bound, for $k=4,p\ge6$ it is
at least $\binom{10}4/7=30$; for $k\ge5,p\ge k+1$ it is at
least $\binom{11}5/7=66$.  The latter minimum increases with $k$,
because the ratio of consecutive minima is
$2(2k+3)/(k+3)>1$.

\medskip
\noindent\emph{Every remaining rational check.}
The columns give the entire extremal digit tuple and the exact
margin $M/(p+1)-S$ in \eqref{eq:rank-floor-target}:
\[
\begin{array}{cc|c|c|c|c|c}
 p&k&(A_1,\ldots,A_{p-1})&c&S&M/(p+1)&M/(p+1)-S\\\hline
 3&2&(1,3)&3/4&2&5/2&1/2\\
 4&2&(1,3,4)&11/20&12/5&3&3/5\\
 5&2&(1,2,4,5)&13/30&83/30&7/2&11/15\\
 4&3&(1,3,5)&4/5&26/5&7&9/5\\
 5&4&(1,3,5,7)&5/6&83/6&21&43/6
\end{array}
\]
The first row is already covered by the rank-three base case and
is included to make the small-$k$ classification complete.
All bounds required by \eqref{eq:rank-support-reduction} now hold,
closing induction on $p$ and proving Theorem~\ref{thm:kk-rank-gap}.
\end{proof}

%% file: continuous.tex
\section{A continuous bound for positive first differences}
\label{sec:continuous}

A positive sequence $(h_i)_{i=0}^d$ is \emph{ultra-log-concave of
order $d$} if its binomial normalization
\[
 a_i=\frac{h_i}{\binom di}\qquad(0\le i\le d)
\]
is log-concave; that is,
$a_i^2\ge a_{i-1}a_{i+1}$ for $1\le i\le d-1$.
For every integer $p\ge1$, the function
$x\mapsto\binom xp$ is strictly increasing from zero to infinity
on $(p-1,\infty)$.

\begin{theorem}\label{thm:continuous}
Let $d\ge4$ be an integer, and let $(h_i)_{i=0}^d$ be a positive real sequence
that is ultra-log-concave of order $d$. Suppose that
\[
 h_0=1,\qquad h_d\ge1,\qquad h_1\ge\frac32d.
\]
Fix an integer $p$ with $3\le p\le d-1$, and suppose that
\[
 m=h_p-h_{p-1}>0,\qquad h_{p+1}-h_p>0.
\]
Let $x>p-1$ be the unique real number such that $m=\binom xp$.
Then
\begin{equation}\label{eq:continuous-bound}
 h_{p+1}-h_p
 <\binom{x}{p+1}-\frac{m}{p+1}.
\end{equation}
\end{theorem}

Neither integrality nor real-rootedness is assumed in this theorem.
In particular, $m$ may be any positive real number arising from the
stated hypotheses. Its application to the Kruskal--Katona operator
will require $m$ to be a positive integer.

\begin{proof}
Put
\[
 B=\binom d{p-1},\qquad C=\binom dp,\qquad
 \beta=\frac BC=\frac p{d-p+1},\qquad
 R=\frac32,\qquad v=h_{p-1}.
\]
We first bound the next difference while keeping $m$ fixed.
Log-concavity of $(a_i)$, applied between indices $0$ and $p$ and
between indices $1$ and $p$, respectively, gives
\begin{equation}\label{eq:cont-interpolation}
 \left(\frac vB\right)^p
 \ge\left(\frac{m+v}C\right)^{p-1},
 \qquad
 \left(\frac vB\right)^{p-1}
 \ge R\left(\frac{m+v}C\right)^{p-2}.
\end{equation}
Indeed, these are the inequalities
$a_{p-1}^p\ge a_0a_p^{p-1}$ and
$a_{p-1}^{p-1}\ge a_1a_p^{p-2}$, using $a_0=1$ and $a_1\ge R$.
For fixed $m>0$, the ratio of the left side to the right side in
each inequality of \eqref{eq:cont-interpolation} is a strictly
increasing function of $v>0$, with limits zero and infinity.
Thus each inequality defines a positive lower endpoint for $v$.
Let $v_0$ be the larger of the two endpoints. Then $v\ge v_0$,
both inequalities hold at $v_0$, and at least one is an equality.

Define
\[
 q=\beta\left(1+\frac m{v_0}\right)>\beta,
 \qquad L=\frac{v_0}{Bq^{p-1}}.
\]
These definitions imply
\[
 \frac{v_0}{B}=Lq^{p-1},\qquad
 \frac{m+v_0}{C}=Lq^p.
\]
Consequently, the two inequalities at $v_0$ in
\eqref{eq:cont-interpolation} are exactly $L\ge1$ and $Lq\ge R$.
At least one is an equality, so
\begin{equation}\label{eq:cont-L}
 L=\max\{1,R/q\}.
\end{equation}

The ultra-log-concavity inequality at index $p$ yields
\[
 h_{p+1}-h_p\le F(v),\qquad
 F(w)=\kappa\frac{(m+w)^2}{w}-m-w,
 \qquad
 \kappa=\frac{p(d-p)}{(p+1)(d-p+1)}.
\]
Here $0<\kappa<1$, and
\[
 F'(w)=-\kappa\frac{m^2}{w^2}-(1-\kappa)<0.
\]
It follows that
\begin{equation}\label{eq:cont-F}
 0<h_{p+1}-h_p\le F(v)\le F(v_0).
\end{equation}
Moreover, $F(v)>0$ implies
\begin{equation}\label{eq:cont-v-upper}
 v<\frac{\kappa}{1-\kappa}m
   =\frac{p(d-p)}{d+1}m<(d-p)m.
\end{equation}

We next check that passing from $v$ to $v_0$ preserves the
constraint at index $d$. For $w>0$, set
\[
 A(w)=\frac{m+w}{C}
       \left(\beta\frac{m+w}{w}\right)^{d-p}.
\]
The ratios $a_{i+1}/a_i$ are nonincreasing. Hence
\[
 1\le a_d
 \le a_p\left(\frac{a_p}{a_{p-1}}\right)^{d-p}
 =A(v).
\]
On the other hand,
\[
 \frac{d}{dw}\log A(w)
 =\frac{w-(d-p)m}{w(m+w)}<0\qquad(0<w\le v),
\]
where the last inequality follows from \eqref{eq:cont-v-upper}.
Since $v_0\le v$, we obtain
\begin{equation}\label{eq:cont-terminal}
 Lq^d=A(v_0)\ge A(v)\ge1.
\end{equation}

For comparison, define
\[
 \widetilde h_0=1,\qquad
 \widetilde h_i=L\binom diq^i\quad(1\le i\le d).
\]
Its binomial normalization is log-concave because $L\ge1$.
It satisfies $\widetilde h_1/d=Lq\ge R$ and
$\widetilde h_d=Lq^d\ge1$, and it has
\[
 \widetilde h_p-\widetilde h_{p-1}=m,
 \qquad
 \widetilde h_{p+1}-\widetilde h_p=F(v_0)>0.
\]
Thus, in view of \eqref{eq:cont-F}, it remains to prove
\eqref{eq:continuous-bound} with $F(v_0)$ on the left.

Set
\[
 t=\frac\beta{q-\beta}>0,\qquad
 c=\frac{(p+1)(q-1)}2,\qquad
 Y=p+1+(p+1)\frac{F(v_0)}m.
\]
Since $\beta=qt/(1+t)$, direct substitution gives
\begin{align}
 Y&=\frac pt+2p-q-t(q+1),\label{eq:cont-Y}\\
 Y-p-1&=(1+t)\left(\frac pt-q-1\right)>0,
 \label{eq:cont-Y-positive}\\
 m&=\frac{Lq^p}{1+t}\binom dp.
 \label{eq:cont-m}
\end{align}
In particular, $Y>p+1$ and $t<p/(q+1)$.
Because $m=\binom xp$,
\[
 \binom{x}{p+1}-\frac m{p+1}
   =\frac{m(x-p-1)}{p+1}.
\]
Therefore, it is enough to show $Y<x$, or equivalently
$\binom Yp<m$.

For $0\le i\le p-1$, put
\[
 \delta_i=q(d-i)-(Y-i)
          =(q-1)(p-i)+t(q+1),
 \qquad
 S=\sum_{i=0}^{p-1}\delta_i=pc+pt(q+1).
\]
Every $\delta_i$ is positive. This is immediate when $q\ge1$.
If $0<q<1$, then \eqref{eq:cont-L} and
\eqref{eq:cont-terminal} give $Rq^{d-1}\ge1$, and hence
\begin{equation}\label{eq:cont-q-small}
 1-q<-\log q\le\frac{\log R}{d-1}
                <\frac1{2(d-1)}.
\end{equation}
Using $p\ge3$ and $p\le d-1$, we have
\[
 p(1-q)<\frac{p}{2(d-1)}\le\frac\beta2<t(q+1),
\]
so $\delta_i>0$ in this case as well.

Since $Y>p+1$, all the following factors are positive, and expansion
of the product gives the strict inequality
\begin{equation}\label{eq:cont-product}
 \frac{q^p\binom dp}{\binom Yp}
 =\prod_{i=0}^{p-1}\left(1+\frac{\delta_i}{Y-i}\right)
 >1+\sum_{i=0}^{p-1}\frac{\delta_i}{Y-i}
 \ge1+\frac SY.
\end{equation}
The strict inequality uses $p\ge3$ and $\delta_i>0$ for every $i$.
By \eqref{eq:cont-m}, it now suffices to prove
\begin{equation}\label{eq:cont-S-target}
 1+\frac SY\ge\frac{1+t}{L}.
\end{equation}
We consider three ranges of $q$.

\medskip
\noindent\emph{Case 1: $q\ge R$.}
Here $L=1$ and $c\ge(p+1)/4\ge1$. The identity
\[
 S-tY=p(c-1)+t\bigl[p(q-1)+q\bigr]+t^2(q+1)>0
\]
proves \eqref{eq:cont-S-target}.

\medskip
\noindent\emph{Case 2: $1\le q\le R$.}
Here $L=R/q$. Define
\[
 E=t\bigl\{R(Y+S)-q(1+t)Y\bigr\}.
\]
Substituting \eqref{eq:cont-Y} and the expression for $S$ yields
the identity
\begin{align}
 E={}&(R-q)(p-qt)
  +\frac34p(p-3)(q-1)t\notag\\
 &+\left\{p\left(\frac32-\frac q2\right)
           +(q-1)\left(2q+\frac32\right)\right\}t^2
  +q(q+1)t^3.
 \label{eq:cont-E}
\end{align}
Since $t<p/(q+1)$, the first summand is nonnegative.
All the other summands are nonnegative, and the coefficients of
$t^2$ and $t^3$ are positive. Thus $E>0$, which implies
\eqref{eq:cont-S-target}.

\medskip
\noindent\emph{Case 3: $0<q<1$.}
Again $L=R/q$, so we use \eqref{eq:cont-E}.
Inequality \eqref{eq:cont-q-small} and $p\le d-1$ imply
$p(1-q)<1/2$. Consequently, the coefficient of $t^2$ in
\eqref{eq:cont-E} satisfies
\[
 p\left(\frac32-\frac q2\right)
 +(q-1)\left(2q+\frac32\right)
 >p-\frac7{4p}\ge\frac p2.
\]
Also, $q(R-q)\le9/16$ for $0<q<1$, and therefore
\[
 (R-q)(p-qt)\ge\frac p2-\frac9{16}t,
 \qquad
 \frac34p(p-3)(q-1)t
 \ge-\frac38(p-3)t.
\]
Discarding the positive cubic term in \eqref{eq:cont-E} now gives
\[
 E>\frac p2-\frac{3p}{8}t+\frac p2t^2
   =\frac p2\left[\left(t-\frac38\right)^2
                  +\frac{55}{64}\right]>0.
\]
This proves \eqref{eq:cont-S-target} in the last case.

Combining \eqref{eq:cont-product}, \eqref{eq:cont-S-target}, and
\eqref{eq:cont-m}, we obtain $\binom Yp<m$. Hence $Y<x$, which
proves the required strict inequality.
\end{proof}

%% file: low_ranks.tex
\section{The first two Kruskal--Katona inequalities}
\label{sec:low-ranks}

The first two ranks admit direct proofs without a trace hypothesis.

\begin{lemma}\label{lem:low-ranks}
Let
\[
 H(t)=\sum_{i=0}^d h_it^i\in\mathbb Z_{\ge0}[t]
\]
be real-rooted with $h_0=1$ and $d=\deg H$, and put $h_i=0$ for $i>d$ and
$g_i=h_i-h_{i-1}$ for $i\ge1$.
If $g_2>0$, then $g_1>0$ and
\begin{equation}\label{eq:low-rank-one}
 g_2<K_1(g_1).
\end{equation}
If $g_2,g_3>0$, then
\begin{equation}\label{eq:low-rank-two}
 g_3<K_2(g_2).
\end{equation}
\end{lemma}

\begin{proof}
Factor $H(t)=\prod_{i=1}^d(1+\lambda_i t)$ with $\lambda_i>0$,
and write $n=h_1=\sum_i\lambda_i$.  The hypotheses involving
$g_2$ require $d>0$.  Since $\prod_i\lambda_i=h_d\ge1$, the
arithmetic--geometric mean inequality gives $n\ge d$.

\emph{Vertices and edges.}
Put $P_2=\sum_i\lambda_i^2$.  The Cauchy--Schwarz inequality gives
$P_2\ge n^2/d\ge n$, and therefore
\[
 g_2=\frac{n^2-P_2}{2}-n
 \le\frac{n^2-3n}{2}
 =\binom{n-1}{2}-1.
\]
In particular, $g_2>0$ forces $n\ge4$, so $g_1=n-1>0$ and
$K_1(g_1)=\binom{n-1}{2}$.  This proves
\eqref{eq:low-rank-one}.

\emph{Edges and triangles.}
Assume that $g_2,g_3>0$ and write
\[
 m=g_2=\binom r2+s,\qquad r\ge2,\qquad 0\le s<r.
\]
The canonical expansion gives
\[
 K:=K_2(m)=\binom r3+\binom s2.
\]
The preceding estimate implies
$m<\binom{n-1}{2}$, and hence $n\ge r+2$.
Adjoin $n-d$ zero parameters, and continue to denote the resulting
$n$ nonnegative parameters by $\lambda_1,\ldots,\lambda_n$.
This leaves every coefficient of $H$ unchanged.  Since
$h_1=n$ and $h_2=n+m$, Newton's inequality for these $n$ parameters
gives
\[
 h_3\le\frac{2(n-2)}{3n(n-1)}h_2^2,
\]
and thus
\begin{equation}\label{eq:low-newton-bound}
 g_3\le B(n,m):=
 \frac{2(n-2)(n+m)^2}{3n(n-1)}-n-m.
\end{equation}

First suppose that $n\ge r+3$.  Regarding the first argument of
$B$ as a real variable $z\ge5$, put $A_z=z^2-4z+2\ge7$.
Direct differentiation and completion of the square give
\[
 3\frac{\partial B(z,m)}{\partial z}
 =-1+\frac4{A_z}
 -\frac{2A_z}{z^2(z-1)^2}
       \left(m-\frac{z^2}{A_z}\right)^2<0.
\]
It follows that $g_3\le B(n,m)\le B(r+3,m)$.
Set $x=r-2\ge0$.  The exact identity
\[
 3(r+3)(r+2)\bigl(K-B(r+3,m)\bigr)=As^2+B_0s+C
\]
holds with
\begin{align*}
 A&=(3x^2+23x+48)/2,\\
 B_0&=-(4x^3+29x^2+81x+84)/2,\\
 C&=x^4+6x^3+21x^2+80x+144.
\end{align*}
Moreover,
\[
\begin{split}
 4(4AC-B_0^2)={}&
 8x^6+96x^5+503x^4+2718x^3\\
 &{}+14807x^2+43608x+48240>0.
\end{split}
\]
Since $A>0$, the expression
\[
 As^2+B_0s+C
 =A\left(s+\frac{B_0}{2A}\right)^2
  +\frac{4AC-B_0^2}{4A}
\]
is positive.  Consequently $K>B(r+3,m)\ge g_3$.

It remains to treat $n=r+2$.  Put
\[
 u=r-1-s\ge0,\qquad y_i=\lambda_i-1\quad(1\le i\le n).
\]
The padded parameters satisfy
\[
 \sum_i y_i=0,\qquad h_2=\binom n2-u,\qquad
 \sum_i y_i^2=2u.
\]
Writing $e_3(y)=\sum_{i<j<\ell}y_iy_jy_\ell$, expansion around
the all-ones vector gives
\[
 h_3=\binom n3-(n-2)u+e_3(y),
\]
and substitution of $n=r+2$ and $s=r-1-u$ yields
\[
 K-g_3=2+\frac{u+u^2}{2}-e_3(y).
\]
As $\sum_i y_i=0$, Newton's identities and the monotonicity of
finite-dimensional $\ell^p$ norms give
\[
 3e_3(y)=\sum_i y_i^3
 \le\sum_i|y_i|^3
 \le\left(\sum_i y_i^2\right)^{3/2}
 =(2u)^{3/2}.
\]
Therefore
\begin{align*}
 6(K-g_3)
 &\ge12+3u^2+3u-4\sqrt2\,u^{3/2}\\
 &=12+3u\left(\sqrt u-\frac{2\sqrt2}{3}\right)^2
          +\frac u3>0.
\end{align*}
This proves \eqref{eq:low-rank-two} in the remaining case.
The argument includes $u=0$ and $n=4$.  When $r=2$ and $m=1$ or
$2$, one has $K=0$, so the same strict inequality shows that these
parameters cannot occur together with $g_3>0$.
\end{proof}

%% file: linear_closure.tex
\section{Restoring the factors \texorpdfstring{$1+t$}{1+t}}
\label{sec:linear-closure}

For a real-rooted polynomial $H(t)=\sum_{i=0}^d h_it^i$ with
nonnegative coefficients and $h_0=1$, set $h_i=0$ outside
$0\le i\le d$, and set $g_i=h_i-h_{i-1}$ for $i\ge0$.
In particular $g_0=1$.
If $d>0$, all coefficients in the support are positive.  Newton's
inequalities imply that the ratios $h_i/h_{i-1}$ strictly decrease,
so there is a $k\ge0$ such that
\[
 g_i>0\quad(1\le i\le k),\qquad
 g_i\le0\quad(i>k).
\]
For $H=1$ take $k=0$.  We call $(g_0,\ldots,g_k)$ the longest
positive difference prefix, counting faces by their cardinality,
with $g_0$ counting the empty face.

\begin{lemma}\label{lem:linear-closure}
Let $H(t)\in\mathbb Z_{\ge0}[t]$ be real-rooted with $H(0)=1$.
If its longest positive difference prefix is the face-number vector
of a simplicial complex, then the same holds for $(1+t)H(t)$.
\end{lemma}

\begin{proof}
Let $\Delta$ realize $(g_0,\ldots,g_k)$, and form its cone by
adjoining a new vertex.  For $0\le i\le k$, the cone has
$g_i+g_{i-1}$ faces of cardinality $i$, where $g_{-1}=0$.
It has $g_k$ faces of cardinality $k+1$.

The differences of the coefficients of $(1+t)H(t)$ are
\[
 \widetilde g_i=g_i+g_{i-1}.
\]
Thus $\widetilde g_i>0$ for $1\le i\le k$,
\[
 \widetilde g_{k+1}=g_k+g_{k+1}\le g_k,
\]
and $\widetilde g_i\le0$ for $i\ge k+2$.
If $\widetilde g_{k+1}>0$, retain exactly that many of the cone's
faces of cardinality $k+1$; otherwise remove all faces of that
cardinality.  These are maximal faces, so deleting any collection
of them preserves closure under taking subsets.  All lower face
numbers remain as required.

When $k=0$, the realizing complex is $\{\varnothing\}$ and its
cone has one vertex.  The desired number of vertices is
$1+g_1=h_1$.  It is an integer between $0$ and $1$, since
$h_1\ge0$ and $g_1\le0$.  Keeping precisely this number of vertices
therefore proves the assertion in this case as well.  This includes
$H=1$, for which the new prefix has no vertex, and $H=1+t$, for
which the new prefix has one vertex.
\end{proof}

%% file: main_proof.tex
\section{Proof of the main theorem and products}
\label{sec:main-proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Remove all factors $1+t$, writing $H=(1+t)^rQ$ as in
Lemma~\ref{lem:trace}. Suppose first that $Q\ne1$, and write
\[
 Q(t)=\sum_{i=0}^e q_it^i,\qquad
 b_0=1,\qquad b_i=q_i-q_{i-1}\quad(i\ge1),
\]
with $q_i=0$ for $i>e$. All coefficients $q_i$, $0\le i\le e$,
are positive. Newton's inequalities imply that
$q_i/\binom ei$ is log-concave. Moreover,
\[
 q_0=1,\qquad q_e\ge1,\qquad q_1/e\ge3/2.
\]

Let $(1,b_1,\ldots,b_\ell)$ be the longest positive difference
prefix of $Q$. We verify \eqref{eq:KK-criterion} for each
$1\le p<\ell$. For $p=1,2$, Lemma~\ref{lem:low-ranks} gives the
required inequalities. For $p\ge3$, both $m=b_p$ and $b_{p+1}$
are positive, and $3\le p\le e-1$. Let $x\ge p$ be defined by
$m=\binom xp$. Theorem~\ref{thm:continuous} and
Theorem~\ref{thm:kk-rank-gap} give
\[
 b_{p+1}<\binom{x}{p+1}-\frac{m}{p+1}\le K_p(m).
\]
The Kruskal--Katona theorem therefore realizes the entire positive
difference prefix of $Q$ as the face-number vector of a simplicial
complex. If $Q=1$, this assertion holds with the complex
$\{\varnothing\}$.

Apply Lemma~\ref{lem:linear-closure} $r$ times. This realizes the
longest positive difference prefix of $H$. Its prefix of length
$k+1$ is obtained by deleting all faces of cardinality greater than
$k$, which preserves the simplicial-complex property. This gives
the vector in the theorem.
\end{proof}

\begin{corollary}\label{cor:products}
Let $H_1,\ldots,H_s\in\mathbb Z_{\ge0}[t]$ be real-rooted and
satisfy $H_j(0)=1$ for every $j$. Every strictly increasing initial
coefficient segment of $H_1\cdots H_s$ has first differences forming
the face-number vector of a simplicial complex.
In particular, this holds for the product of two irreducible cubic
polynomials satisfying these hypotheses, and for multiplication by
any further such cubic factor.
\end{corollary}

\begin{proof}
The product has nonnegative integer coefficients, constant term one,
and only real zeros. Apply Theorem~\ref{thm:main}.
\end{proof}

Irreducibility is thus unnecessary for the product conclusion.
The arithmetic content of the argument lies in the trace reduction,
while the two estimates in Sections~\ref{sec:kk-rank-gap}
and~\ref{sec:continuous} apply beyond polynomial factorization.

\begin{remark}
The proof is numerical in the sense of the Kruskal--Katona criterion:
once the first differences are known, the usual colexicographic
construction produces a realizing complex. It does not assert that
this complex is pure, flag, shellable, or the boundary of a polytope.
\end{remark}